\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,enumitem,needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[unicode,bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\usepackage{bookmark}
\usepackage{etoolbox}
\setlist{leftmargin=*,itemsep=2pt,topsep=3pt,parsep=1pt}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\B}{\mathcal B}

\newcommand{\smallset}[2]{\mathcal S_{#1}(#2)}

\newcommand{\vecop}{\operatorname{vec}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\scor}{\operatorname{score}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\lc}{\operatorname{lc}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\hts}{\operatorname{ht}}
\newcommand{\ctr}{\mathsf{Center}}
\newcommand{\base}{\mathsf{Start}}

\newcommand{\mainalg}{\mathsf{Test}}
\newcommand{\heading}[1]{\par\smallskip\noindent{\bfseries\color{MSInk}#1}\enspace\ignorespaces}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\hx}[1]{\href{https://hexagonmath.org/#1}{Hexagon \texttt{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}
\newcommand{\MSMain}{thm:main}
\newcommand{\MSProofSection}{sec:algorithm}
\newcommand{\MSProofURL}{https://github.com/tomabou/math/tree/03a08dc173b9beb14ae26e0dd7b71c84de6d29e5/determinant-sum-pit}
\newcommand{\MSProofID}{03a08dc1}
\newcommand{\MSAuthor}{Kazuki Matoya}
\newcommand{\MSTextWidth}{158mm}
\newcommand{\ENtitle}{Deterministic Identity Testing for Fixed Sums of Determinants with Bounded Coefficient Rank}
\newcommand{\ENdisplay}{Deterministic Identity Testing for Fixed Sums\\of Determinants with Bounded Coefficient Rank}
\newcommand{\MSTitle}{\ENtitle}
\newcommand{\MSDisplayTitle}{\ENdisplay}
\newcommand{\MSShortTitle}{Identity Testing for Fixed Sums of Determinants}
\newcommand{\MSRecord}{Hexagon 2612.13433}
\newcommand{\MSRecordLink}{https://hexagonmath.org/2612.13433}
\newcommand{\MSBeforeDate}{Revision of \href{https://hexagonmath.org/2612.13433v1}{v1}\enspace\textperiodcentered\enspace }
\newcommand{\MSDate}{1 January 2027}
\newcommand{\MSProofHeading}{Algorithm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\RequirePackage{geometry,xcolor,fancyhdr,titlesec,hyperref,etoolbox}
\providecommand{\MSTextWidth}{158mm}
\providecommand{\MSAuthor}{Kazuki Matoya}
\providecommand{\MSOrcid}{0009-0003-6714-827X}
\providecommand{\MSAuthorPage}{https://github.com/tomabou}
\providecommand{\MSDisplayTitle}{\MSTitle}
\providecommand{\MSPaperTitle}{\MSTitle}
\providecommand{\MSDate}{\today}
\providecommand{\MSRecord}{Preprint}
\providecommand{\MSRecordLink}{}
\providecommand{\MSBeforeDate}{}
\providecommand{\MSMain}{thm:main}
\providecommand{\MSProofSection}{sec:verification}
\providecommand{\MSProofURL}{}
\providecommand{\MSProofID}{}
\providecommand{\MSProofFile}{}
\providecommand{\MSDeclaration}{}
\providecommand{\MSProofHeading}{Formal verification}
\providecommand{\MSShortTitle}{\MSTitle}
\providecommand{\MSIfLink}[2]{\ifdefempty{#1}{#2}{\href{#1}{#2}}}
\definecolor{MSInk}{HTML}{15364A}
\definecolor{MSAccent}{HTML}{00635E}
\definecolor{MSSlate}{HTML}{41576A}
\definecolor{MSRule}{HTML}{A0BABB}
\title{\MSTitle}
\author{\MSAuthor}
\date{\MSDate}
\hypersetup{pdfauthor={\MSAuthor},pdftitle={\MSPaperTitle},pdflang={en},
  pdfdisplaydoctitle=true,colorlinks=true,linkcolor=MSAccent,
  citecolor=MSAccent,urlcolor=MSAccent,bookmarksnumbered=true}
\newcommand{\MSRoman}{\fontfamily{lmr}\selectfont}
\newcommand{\MSSans}{\fontfamily{lmss}\selectfont}
\newcommand{\MSPageNumber}{{\small\MSSans\color{MSInk}\thepage}}
\fancypagestyle{msopening}{\fancyhf{}\fancyfoot[C]{\MSPageNumber}%
 }
\titleformat{\section}{\normalfont\MSRoman\bfseries\fontsize{14}{17}\selectfont\color{MSInk}}%
  {\textcolor{MSAccent}{\thesection}}{.68em}{}
\titleformat{\subsection}{\normalfont\MSRoman\bfseries\fontsize{12}{15}\selectfont\color{MSInk}}%
  {\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{2.6ex plus .9ex minus .3ex}{1.25ex plus .25ex}
\titlespacing*{\subsection}{0pt}{2.2ex plus .7ex minus .2ex}{.85ex plus .25ex}
\newcommand{\MSRuleLine}[2]{\par\nobreak\nointerlineskip
  \hbox{\color{#1}\rule{\linewidth}{#2}}\par\nobreak}
\renewcommand{\maketitle}{%
  \thispagestyle{msopening}\pdfbookmark[1]{Title and abstract}{msopening}%
  \begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}%
  {\MSSans\small\color{MSSlate}\MSIfLink{\MSRecordLink}{\textbf{\MSRecord}}%
     \hfill\MSBeforeDate\MSDate\par}
  \vspace{6pt}\MSRuleLine{MSAccent}{.85pt}\vspace{10pt}%
  {\MSRoman\bfseries\fontsize{18}{21.6}\selectfont\color{MSInk}%
    \raggedright\MSDisplayTitle\par}
  \vspace{7pt}%
  {\MSRoman\large\color{MSInk}\MSAuthor
    \hfill{\MSSans\footnotesize\href{https://orcid.org/\MSOrcid}{ORCID \MSOrcid}%
    \hspace{1.2em}\href{\MSAuthorPage}{Contact}}\par}
  \vspace{8pt}\MSRuleLine{MSRule}{.45pt}\vspace{7pt}%
  \endgroup}
\renewenvironment{abstract}{\par\begingroup\small\setlength{\parindent}{0pt}%
  \setlength{\parskip}{2.5pt}\textbf{\color{MSInk}Abstract.}\enspace\ignorespaces}%
  {\par\endgroup\nobreak\vspace{6pt}}
\newcommand{\MSGuide}[1]{%
  \begingroup\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}%
  \MSRuleLine{MSRule}{.45pt}\vspace{6pt}%
  {\MSSans\small\bfseries\hyperref[\MSMain]{Theorem~\ref*{\MSMain}}%
   \hspace{1.3em}\hyperref[\MSProofSection]{\MSProofHeading}%
   \ifdefempty{\MSProofURL}{}{\hfill\href{\MSProofURL}{Proof sources \texttt{\MSProofID}}}\par}
  \ifdefempty{\MSProofFile}{}{%
   \vspace{2pt}{\small\color{MSSlate}\MSSans Lean 4\enspace
      \href{\MSProofFile}{\texttt{\MSDeclaration}}\par}%
  }%
  \vspace{2pt}{\small\color{MSSlate}\raggedright #1\par}%
  \vspace{6pt}\MSRuleLine{MSRule}{.45pt}\endgroup}
\hypersetup{pdfsubject={Polynomial identity testing, commutative determinants and coefficient rank}}
\newcommand{\algstart}[1]{\par\medskip\noindent\begin{minipage}{\linewidth}%
  \MSRuleLine{MSAccent}{.7pt}\vspace{4pt}{\noindent\bfseries\color{MSInk}#1\par}%
  \begin{enumerate}[label={\color{MSAccent}\bfseries\arabic*.},leftmargin=1.75em,topsep=3pt,itemsep=3pt]}
\newcommand{\algend}{\end{enumerate}\vspace{2pt}\MSRuleLine{MSRule}{.5pt}%
  \end{minipage}\par\medskip}
\newcommand{\cube}[2]{%
  \begin{tikzpicture}[baseline=0pt,x=1cm,y=1cm,vertex/.style={circle,inner sep=0pt,minimum size=4pt,fill=MSSlate},
      trial/.style={circle,inner sep=0pt,minimum size=5.6pt,fill=MSAccent},
      edge/.style={MSRule,thin},chosen/.style={MSAccent,very thick},
      every node/.style={font=\small}]
    \coordinate (a) at (0,0);
    \coordinate (b) at (2.65,0);
    \coordinate (c) at (0,1.38);
    \coordinate (d) at (2.65,1.38);
    \coordinate (e) at (.93,.68);
    \coordinate (f) at (3.58,.68);
    \coordinate (g) at (.93,2.06);
    \coordinate (h) at (3.58,2.06);
    \draw[edge] (a)--(b)--(d)--(c)--cycle (e)--(f)--(h)--(g)--cycle
      (a)--(e) (b)--(f) (c)--(g) (d)--(h);
    \foreach \v in {a,b,c,d,e,f,g,h} \node[vertex] at (\v) {};
    \ifnum#1=1
      \draw[chosen] (a)--(b) (a)--(c) (a)--(e);
      \foreach \v in {a,b,c,e} \node[trial] at (\v) {};
      \node[below left,text=MSAccent] at (a) {$000$};
      \node[left,text=MSSlate] at (g) {$011$};
    \else
      \draw[chosen,-{Stealth[length=5pt]},shorten >=3.5pt] (g)--(h);
      \node[trial] at (g) {};
      \node[below left,text=MSSlate] at (a) {$000$};
      \node[left,text=MSAccent] at (g) {$011$};
      \node[above,text=MSAccent] at (2.255,2.06) {$+e_1$};
    \fi
    \node[circle,inner sep=0pt,minimum size=6.2pt,fill=MSInk] at (h) {};
    \node[right,text=MSInk] at (h) {$111$};
    \node[below,text=MSInk] at (1.79,-.42) {#2};
  \end{tikzpicture}}
\begin{document}

\maketitle

\begin{abstract}
When is a weighted sum of determinants the zero polynomial? We consider $s$ square matrices of order at most $m$ whose entries are affine functions of the same $n$ variables. In each matrix, the coefficient matrix of each variable has rank at most $d$. For fixed $s$ and $d$, we give a deterministic test that runs in polynomial time in $m+n$ over any field. Chatterjee, Ghosh, Gurjar and Raj tested equality of two determinants for $d=1$. We allow any fixed number of determinants and any fixed rank bound. The key is to construct one polynomial-size set of evaluation points over an extension field that works for every choice of weights. This also lets us find a basis for all linear relations among the determinants in polynomial time. Lean 4 verifies the identity test and its cost.
\end{abstract}
\MSGuide{Idea in Section~\ref{sec:idea}. Spanning argument in Sections~\ref{sec:eval}--\ref{sec:transfer}. Cost bounds in Section~\ref{sec:cost}. Common center proof in Appendix~\ref{app:center}.}

\Needspace{5\baselineskip}
\section{Introduction}\label{sec:intro}

Two $n\times n$ matrices can agree on $2^n-1$ principal minors and disagree
on the last one. Take the zero matrix and the permutation matrix $S$ of an
$n$-cycle, with $n\ge2$. Every nonempty proper principal submatrix of $S$
has a zero row, yet $S$ is invertible. For $X=\diag(x_1,\ldots,x_n)$,
only the identity and the cycle contribute to the expansion, giving
\begin{equation}\label{eq:cycle}
  \det(I-XS)-\det I=-x_1\cdots x_n.
\end{equation}
Thus even changing $n-1$ coordinates from the origin cannot reveal the difference.

Given $B_1,\ldots,B_s$ of order $n$, which weights satisfy $\sum_j c_j\det B_j[I,I]=0$
for every $I\subseteq[n]$? For fixed $s$ we solve these $2^n$ equations
in deterministic polynomial time over any field (Corollary~\ref{cor:relations}).

By row multilinearity, this system is equivalent to $\sum_j c_j\det(I+XB_j)=0$
as a polynomial identity. Here $x_i$ affects only row $i$. Our theorem allows
any fixed bound on its coefficient rank.

The input consists of explicit square matrices $A_{j0},\ldots,A_{jn}$ of
order $m_j\le m$ and weights $c_j$ over a field $K$, for $1\le j\le s$. Write
\begin{equation}\label{eq:input}
 M_j(x)=A_{j0}+\sum_{i=1}^n x_i A_{ji},\qquad
 F_j(x)=\det M_j(x),\qquad P(x)=\sum_{j=1}^s c_j F_j(x).
\end{equation}
We ask whether $P=0$ in the polynomial ring $K[x_1,\ldots,x_n]$ in commuting variables.

\Needspace{5\baselineskip}
\begin{theorem}\label{thm:main}
For every fixed $s,d\in\N$ there are deterministic algorithms and polynomials
$T_{s,d},B_{s,d}$ with the following guarantees.
If $\rk_K A_{ji}\le d$ for all $j$ and $i\ge 1$, the answer is $1$ exactly
when $P=0$, and $0$ otherwise.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Over every field $K$, the number of elementary operations is at most
$T_{s,d}(m+n)$.
\item Over $\Q$, a direct arithmetic algorithm has the same time bound.
If each input scalar uses at most $H$ bits, all intermediate scalars,
including the integers used to reduce fractions, have bit length at most
$B_{s,d}(m+n+H)$.
\end{enumerate}
\end{theorem}

The model charges one unit for a field operation, a zero test, an elementary
index operation or comparison, or a single array access. The bounds include
initialization from the dimensions and hold even if the rank promise fails.
The degrees and coefficients of both polynomials may depend on $s,d$.
We use $\N=\{0,1,\ldots\}$ and $[n]=\{1,\ldots,n\}$.
The rational algorithm needs no precision parameter. We use explicit dimension
ranges and dense input arrays, so one may take $H$ to be the total bit
length of the scalar data.

\Needspace{5\baselineskip}
\subsection{Related work}\label{sec:related}

\heading{One determinant.}
Edmonds~\cite{Edmonds} related systems of distinct representatives to ranks
of matrices with indeterminate entries and asked about repeated variables.
For a square affine pencil, the symbolic rank is full precisely when its
determinant is a nonzero polynomial. Random evaluation also works for the sum
in~\eqref{eq:input}. Since $\deg P\le m$, independent uniform coordinates
from a finite set $\Gamma$ in an extension field miss a nonzero $P$ with
probability at most $m/|\Gamma|$ by the polynomial identity bound
of Zippel and Schwartz~\cite{Zippel,Schwartz}.

For rank-one coefficients and zero constant term, the pencil is
$U\diag(x)V$. Cauchy--Binet identifies the coefficient of each squarefree
monomial of the right degree with the product of two minors. Existence of a
nonzero coefficient is a common independence question for two linear
matroids~\cite{Lovasz}. Ivanyos, Karpinski and Saxena~\cite{IKS} allow an
arbitrary constant term. Gurjar and Thierauf~\cite{GT} give a
quasipolynomial isolation construction for linear matroid intersection
and an application to black-box identity testing.

Matoya~\cite{RankTwo,Fast} treats coefficient rank two, and
\cite[Theorem~1]{Bounded} gives deterministic polynomial time for the
commutative rank of one rectangular pencil for every fixed $d$. We use a
stronger ingredient of that argument. Theorem~3 of~\cite{Bounded} locates
a center from which \emph{every} nonvanishing bounded-degree polynomial
test on a response matrix can succeed after a change in few coordinates.
The test may be chosen after the center. We give the proof in
Appendix~\ref{app:center}.

\heading{Two determinants and principal minors.}
The coefficient of $\prod_{i\in I}x_i$ in $\det(I_n+\diag(x)A)$ is
$\det A[I,I]$, by multilinearity in the rows. Hence equality of two such
polynomials asks whether all corresponding principal minors agree.
Chatterjee, Ghosh, Gurjar and Raj~\cite[Theorems~1.2 and~1.3 of the full version]{CGGR}
give a deterministic polynomial-time algorithm for principal minor equivalence
and use it to test equality of two affine determinants with rank-one variable
coefficients over any field. This gives $s=2,d=1$ here, since we can append a scalar weight as a
constant diagonal block of order one and pad by identities. Aravind,
Chatterjee, Ghosh, Gurjar, Raj and Saha~\cite[Theorems~1.1 and~1.2 of the full version]{ACGGRS}
subsequently placed principal minor equivalence in NC. They also give a
randomized reconstruction algorithm from black-box queries under additional
field assumptions.

In the language of the opening question, equivalence tests the particular
relation $(1,-1)$. We recover the entire space of relations for any fixed
number of matrices. The generating determinant above fits~\eqref{eq:input}
because $x_i$ affects only row $i$.

\heading{Bounded occurrences and sums.}
A read-$d$ determinant has a matrix of constants and variables in which
each variable occurs at most $d$ times~\cite{AJ}. Its variable coefficients
have rank at most $d$. Conversely, write one of our pencils as
$A+UX_d(x)V$, where $X_d(x)=\diag(x_1 I_d,\ldots,x_n I_d)$, by factoring
each coefficient through $K^d$. Block elimination gives
\begin{equation}\label{eq:read}
 \det\begin{pmatrix} A&U&0\\0&I&X_d(x)\\ V&0&I\end{pmatrix}
 =\det(A+UX_d(x)V).
\end{equation}
Indeed, subtract $U$ times the second block row from the first, then add
$UX_d(x)$ times the third. This extends the rank-one conversion
in~\cite[Lemma~4.3]{GT}. The order grows by $2nd$. Thus Theorem~\ref{thm:main}
also tests a fixed sum of read-$d$ determinants. Joglekar~\cite[Theorem~1]{Joglekar}
studies the expressive power of such sums for $d=1$, proving that the
permanent requires exponentially many summands outside characteristic two.

Gurjar, Korwar, Saxena and Thierauf~\cite{GKST} give a polynomial-time
white-box test for a fixed sum of read-once oblivious arithmetic branching
programs, even with different variable orders. Kintali~\cite{Kintali}
treats bounded-read arithmetic formulas. In these models a variable's
occurrences are restricted in a branching program or a formula. Here the
restriction is on the input to a determinant. Expanding the determinant
into a formula need not preserve that restriction.

\heading{Rank concentration.}
Shifting a vector of polynomials to expose a basis of its coefficients on
small supports is central to the work of Agrawal, Saha and Saxena~\cite{ASS}
and Forbes, Saptharishi and Shpilka~\cite{FSS}. In particular,
\cite[Corollary~3.22 of the full version]{FSS} gives support
$\lfloor\log_2 s\rfloor$ for $s$ coordinates under a suitable symbolic shift,
using Hasse derivatives. Section~\ref{sec:eval} proves the evaluation form
needed here directly. Its combination with the common center theorem turns
a statement about a generic shift into a deterministic search for the
given pencils.

\Needspace{5\baselineskip}
\subsection{The idea of the algorithm}\label{sec:idea}

In~\eqref{eq:cycle}, the obstacle is the choice of the origin. From $(0,1,\ldots,1)$
we need to change just the first coordinate to see the difference.
Can one center expose every possible failure of cancellation?

Consider the row $f(x)=(F_1(x),\ldots,F_s(x))$ over an infinite extension
of $K$. Testing $P=0$ asks whether the column of weights annihilates the
span of these rows. We can therefore look for a small set of points
that captures the whole span. The same points will serve every choice
of weights.

\begin{figure}[ht]
\centering
\cube{1}{From the origin}\hspace{2.3cm}\cube{2}{From a new center}
\caption{For~\eqref{eq:cycle} with $n=3$, the origin and its three neighbors
give the same row $(1,1)$. At $011$ and $111$ the rows are $(1,1)$ and
$(0,1)$. A single coordinate change now suffices.}
\label{fig:cube}
\end{figure}

Assume $s\ge1$. A basis of rows has a nonzero square minor. We show that its rows can
be taken near \emph{one} center, each using at most
$\ell=\lfloor\log_2 s\rfloor$ extra coordinates. This leaves the task of
finding a useful center. The minor can still have large degree as a function
of the center, even for two rows.

First find candidate starting points at one of which all nonzero determinants
survive. Near such a point we can factor a common scalar out of each
column of the minor. The remaining entries describe how each determinant
changes under a sparse perturbation. In a matrix representation of each change, one
variable affects at most $d$ rows. The resulting minor has degree at most
$sd\ell$ in the entries of the response matrix. We can now run the common center search
on all pencils together. It uses the matrices alone. Neither the basis
nor the minor has to be identified. The last step evaluates the original
sum on a small grid around each center.

\Needspace{5\baselineskip}
\section{A basis near one point}\label{sec:eval}

We work over an infinite field $E$. Later $E$ will be $K(t)$ or $\Q$.
For a vector $v\in E^n$, let $\supp v=\{i:v_i\ne0\}$. Write $v_T$ for
the vector that agrees with $v$ on $T$ and is zero elsewhere.

\heading{Two elementary facts.}
A nonzero polynomial of individual degrees at most $D$ has a nonzero value
on $\Gamma^n$ whenever $|\Gamma|>D$. Indeed, choose values for the first
$n-1$ variables that keep a nonzero coefficient in the last variable, then
avoid its roots. Induction starts with a nonzero constant. Over an infinite
field a finite list of nonzero polynomials can consequently be kept nonzero
at once, by applying the assertion to their product.

For a polynomial row $f=(f_1,\ldots,f_s)$, put
\[
 W=\spn_E\{f(x):x\in E^n\},\qquad r=\dim_E W.
\]
The space $W$ equals the span of the coefficient rows of $f$. Every evaluation is a
linear combination of coefficient rows, and any column annihilating all
evaluations annihilates every coefficient by the first fact. The two spaces
thus have the same annihilator.

\Needspace{5\baselineskip}
\begin{lemma}[Sparse changes of the rows]\label{lem:sparse}
Suppose $r>0$. There are $r$ columns $J$ and $r$ fixed vectors
$v_1,\ldots,v_r$ with $|\supp v_i|\le\lfloor\log_2 r\rfloor$ such that
\begin{equation}\label{eq:Delta}
 H(x)=\det\big(f_j(x+v_i)\big)_{1\le i\le r,\,j\in J}
\end{equation}
is a nonzero polynomial.
\end{lemma}

\begin{proof}
Choose a basis of evaluation rows and a nonsingular minor in columns $J$.
Taking the evaluation points as the $v_i$ makes $H(0)\ne0$.
Keep $J$ fixed and choose shifts with $H\ne0$ minimizing
$\sum_i|\supp v_i|$.

Fix a row, write $w$ for its shift and $S=\supp w$, and let $g$ be the
restriction of $f$ to $J$. At a center $x$, replacing that row by $u\in E^r$
gives a linear functional $D_x(u)$, with
\[
 D_x(g(x+w))=H(x),\qquad
 D_x(g(x+v))=0\quad\text{if }|\supp v|<|S|.
\]
The second equality holds at every $x$ by minimality.
Choose $b$ for which $H(b-w_{S\setminus T})\ne0$ for every $T\subseteq S$.
Each translate of $H$ is nonzero, so a common $b$ exists.

We claim that the $2^{|S|}$ rows $g(b+w_T)$ are independent. In a nontrivial
relation, choose an inclusion-maximal $T$ having a nonzero coefficient.
Apply $D_x$ at $x=b-w_{S\setminus T}$. The row for $T$ contributes $H(x)\ne0$
before multiplication by its coefficient. For every other $U$ with nonzero
coefficient, some element of $T$ is missing from $U$. Hence
\[
 b+w_U=x+(w_U+w_{S\setminus T}),\qquad
 \supp(w_U+w_{S\setminus T})\subsetneq S.
\]
Its contribution vanishes. This contradicts the relation and proves
$2^{|S|}\le r$. The same argument applies to each row.
\end{proof}

\heading{Sharpness.}
Take the $2^k$ monomials $\prod_{i\in T}x_i$ for $T\subseteq[k]$,
each a diagonal determinant with coefficient ranks at most one. For every
center $b$, their span contains the nonzero polynomial
$\prod_{i=1}^k(x_i-b_i)$. It vanishes whenever fewer than $k$ coordinates
change from $b$. Thus the support bound for a basis about one point is sharp
already for this family. The final search below also pays for finding the
center.

\Needspace{5\baselineskip}
\section{Response matrices and the common center}\label{sec:center}

This section specifies the search subroutine. It accepts a matrix divided into
blocks and a grid. Its guarantee concerns polynomials in a different matrix,
the response. Keeping these two matrices distinct will also clarify why the
algorithm never evaluates the minor in Lemma~\ref{lem:sparse}.

\Needspace{7\baselineskip}
\subsection{Translation and restriction}\label{sec:translation}

Let $C$ be an $n$ by $n$ array of $b$ by $b$ blocks over $E$, put $N=nb$,
and let $X_b(u)=\diag(u_1 I_b,\ldots,u_n I_b)$. Write
\[
 D_C(u)=I_N-X_b(u)C,\qquad \Delta_C(u)=\det D_C(u).
\]
We call $u$ \emph{regular} for $C$ if $\Delta_C(u)\ne0$. Zero is regular.
At a regular point define the response and the translated array by
\begin{equation}\label{eq:response}
 R_C(u)=D_C(u)^{-1}X_b(u),\qquad
 C^u=C+CR_C(u)C=C D_C(u)^{-1}.
\end{equation}
Indeed, $D_C(u)^{-1}=I_N+R_C(u)C$. A test on a few blocks of $C^u$
is therefore a test of the same or lower degree in $R_C(u)$.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:translation}
If $z$ is regular and $R=R_C(z)$, then for all $y$,
\begin{equation}\label{eq:prod}
 D_C(z+y)=D_{C^z}(y)D_C(z).
\end{equation}
Thus $z+y$ is regular for $C$ precisely when $y$ is regular for $C^z$.
In this case
\begin{align}
 R_C(z+y)&=R+(I_N+RC)R_{C^z}(y)(I_N+CR),\label{eq:trans}\\
 C^{z+y}&=(C^z)^y.\label{eq:assoc}
\end{align}
If $y$ is supported on an ordered subset $I$ of block labels, $\Delta_C(y)$
is the determinant for the principal block restriction $C[I]$ at the
restricted point $y|_I$. At a regular point the response is the restricted
response padded with zeros.
\end{lemma}
\begin{proof}
Use $C^z D_C(z)=C$ to expand~\eqref{eq:prod}. Invert this
product and multiply on the left by $C$ to get~\eqref{eq:assoc}.
Left multiplication of the right side of~\eqref{eq:trans} by $D_C(z+y)$
gives $X_b(z)-X_b(y)CR+X_b(y)(I_N+CR)=X_b(z+y)$.
For the last assertion, put the labels in $I$ first. The matrices have form
\[
 D_C(y)=\begin{pmatrix}D_{C[I]}(y|_I)& *\\0&I_{\!N-b|I|}\end{pmatrix},
 \qquad X_b(y)=\begin{pmatrix}X_b(y|_I)&0\\0&0\end{pmatrix}.
\]
The determinant and inverse product have the stated form.
\end{proof}

\Needspace{5\baselineskip}
\subsection{What the search computes}\label{sec:contract}

Fix a block size $b$ and a degree bound $h_0$. A test $p$ of arity $k_p$
is an integer polynomial in the entries of an array on $k_p$ labels.
For a finite family $\B$, define
\[
 \scor(C)=\sum_{p\in\B}\ \sum_{\substack{I\subseteq[n]\\ |I|=k_p}}
      {\bf1}\{p(C[I])\ne0\}.
\]
Labels in $I$ are always read in increasing order. Each pair $(p,I)$ counts
once. Taking empty maxima and the degree of the zero test to be zero, put
\begin{equation}\label{eq:bounds}
\begin{aligned}
 \alpha&=\max_{p\in\B} k_p,&
 Q&=|\B|(n+1)^\alpha,\\
 h_*&=\max\bigl(\{h_0\}\cup\{\deg p:p\in\B\}\bigr),&
 B&=(Q+1)\bigl(N+h_*(N+1)\bigr).
\end{aligned}
\end{equation}
The integer $Q$ bounds the score. The number $B$ bounds the exclusions in
a grid search. Given a finite ordered grid $\Gamma\subset E$, use
\[
 \smallset{k}{a}=\{y\in(\Gamma\cup\{0\})^a:|\supp y|<k\}.
\]
The inequality is strict. In particular, $\smallset{1}{a}$ contains just zero.

\Needspace{5\baselineskip}
\begin{theorem}[Common center, {\cite[Theorem~3]{Bounded}}]\label{thm:common}
For fixed $b,h_0$ there are a finite test family $\B$ and an integer $L\ge1$,
independent of $n,E,C$, with the following property. Let $|\Gamma|>B$.
Suppose $z$ is regular and no $y\in\smallset{L}{n}$ with $z+y$ regular
increases the score from $C^z$ to $C^{z+y}$. For every polynomial $\phi$
over $E$ of total degree at most $h_0$ in $N^2$ entries,
\[
 \begin{aligned}
 &\exists u\text{ regular with }\phi(R_C(u))\ne0\\
 &\qquad\Longleftrightarrow\
 \exists y\in\smallset{L}{n}\text{ with }z+y\text{ regular and }
                  \phi(R_C(z+y))\ne0 .
 \end{aligned}
\]
\end{theorem}

Appendix~\ref{app:center} proves the theorem and describes a finite
preparation of the tests. For $h_0=0$ the assertion also follows at once
with no tests and $L=1$.

\algstart{Subroutine $\ctr(C)$ for fixed $(b,h_0)$ and grid $\Gamma$}
\item Start at $z=0$.
\item For $Q$ passes scan $y\in\smallset{L}{n}$ in a fixed order.
Skip singular $z+y$. Retain the first $y$ with
$\scor(C^{z+y})>\scor(C^z)$. After the scan add the retained $y$ to $z$
if there is one.
\item Return $z$.
\algend

Each accepted change preserves regularity and increases an integer between
zero and $Q$. A pass that fails leaves the next pass unchanged. If all
passes succeed, the score reaches its upper bound. Thus the returned $z$
satisfies Theorem~\ref{thm:common}, including when $Q=0$. The algorithm
recomputes each $C^w$ from $C$ and $w$. This detail keeps scalar sizes
under control in Section~\ref{sec:cost}.

\Needspace{5\baselineskip}
\section{Preserving an evaluation minor}\label{sec:transfer}

Return to~\eqref{eq:input} over $E$. By adjoining identity blocks we may
give all pencils order $m$. Factor $A_{ji}=U_{ji}V_{ji}$ through $E^d$
for $i\ge1$, using zero columns and rows when necessary. Concatenate the
$U_{ji}$ horizontally and the $V_{ji}$ vertically to obtain
\[
 M_j(x)=A_{j0}+U_j X_d(x)V_j.
\]
Call $a\in E^n$ a \emph{good base} if
\begin{equation}\label{eq:good}
 F_j\ne0\text{ as a polynomial}\quad\Longrightarrow\quad F_j(a)\ne0
 \qquad (1\le j\le s).
\end{equation}
Section~\ref{sec:algorithm} will find a list containing such a base.
All the computations below are defined for every candidate.

\Needspace{5\baselineskip}
\subsection{One response for all columns}

Choose $G_j$ with $M_j(a)G_j M_j(a)=M_j(a)$ and set $C_j=-V_jG_jU_j$.
If $M_j(a)$ is invertible, then $G_j=M_j(a)^{-1}$.
Take the direct sum of the $C_j$ and group the indices by variable.
The resulting $C$ has $n$ blocks per side, each of width $b=sd$, so $N=nsd$. In the original
order $X_{sd}(u)$ becomes the direct sum of $s$ copies of $X_d(u)$. Thus
\begin{equation}\label{eq:joint}
 \Delta_C(u)=\prod_j\Delta_{C_j}(u),\qquad
 R_C(u)\ \simeq\ \bigoplus_j R_{C_j}(u)
\end{equation}
at a regular point, where $\simeq$ denotes the same simultaneous permutation
of rows and columns. Write $Y_j$ for the submatrix of an arbitrary $N$ by
$N$ matrix $Y$ on the indices belonging to $j$, in their original order.

\Needspace{5\baselineskip}
\begin{lemma}[Column factors]\label{lem:column}
Let $a$ be good. For $u$ regular for $C$ and arbitrary $v\in E^n$,
\begin{align}
 F_j(a+u+v)&=F_j(a+u)\,\psi_{j,v}(R_C(u)),\label{eq:factor}\\
 \psi_{j,v}(Y)&=\det\!\big(I_{nd}-X_d(v)(C_j+C_jY_jC_j)\big).\label{eq:psi}
\end{align}
If $F_j\ne0$ then $F_j(a+u)\ne0$. Moreover $\deg_Y\psi_{j,v}\le d|\supp v|$.
\end{lemma}
\begin{proof}
For a zero polynomial the identity is automatic. Otherwise factor out
$M_j(a)$ and use $\det(I+AB)=\det(I+BA)$ to obtain, for all $w$,
\[
 F_j(a+w)=F_j(a)\det(I_{nd}+X_d(w)V_jG_jU_j)
         =F_j(a)\Delta_{C_j}(w).
\]
The determinant identity follows by eliminating either off-diagonal block
in $\left(\begin{smallmatrix}I&A\\-B&I\end{smallmatrix}\right)$.
Now~\eqref{eq:joint} gives the nonvanishing at $a+u$. Apply~\eqref{eq:prod}
to $C_j$ at $u$ with increment $v$, and use~\eqref{eq:response}.
This proves~\eqref{eq:factor} even when $u+v$ is singular. In~\eqref{eq:psi}
only rows belonging to $\supp v$ may differ from identity rows. Each is
affine in $Y$, giving the bound by multilinearity.
\end{proof}

\heading{The cycle again.}
For~\eqref{eq:cycle}, take $a=0$, $U_1=I$, $V_1=-S$, so $C_1=S$.
Use $F_2=1$ and shifts $0,e_1$.
The evaluation minor and its column-scaled version are
\[
 \det\begin{pmatrix}F_1(u)&1\\F_1(u+e_1)&1\end{pmatrix}
   =\prod_{i=2}^{n} u_i,\qquad
 \frac{\prod_{i=2}^{n}u_i}{1-\prod_{i=1}^{n}u_i}
   =(S+S R_S(u)S)_{11}.
\]
The last equality follows by applying~\eqref{eq:factor} to $v=e_1$.
The original minor has degree $n-1$. After scaling it is affine in the
response entries. This distinction between the two notions of degree is
what permits a fixed search bound.

\Needspace{5\baselineskip}
\subsection{From a good base to a spanning set}

Put $\ell=\lfloor\log_2 s\rfloor$ for $s\ge1$ and $\ell=0$ for $s=0$.
For the joint array choose the data of Theorem~\ref{thm:common} at
\begin{equation}\label{eq:params}
 b=sd,\qquad h_0=sd\ell.
\end{equation}
Denote the resulting $L,Q,B$ by $L_2,Q_2,B_2$.

\Needspace{5\baselineskip}
\begin{proposition}\label{prop:span}
Let $|\Gamma|>\max\{B_2,m\}$ and $a$ be good. Put $z=\ctr(C)$ for
the data in~\eqref{eq:params}. Then
\begin{equation}\label{eq:spanning}
 \spn_E\{f(a+z+q):q\in\smallset{L_2+\ell}{n}\}
    =\spn_E\{f(x):x\in E^n\},\qquad f=(F_1,\ldots,F_s).
\end{equation}
\end{proposition}
\begin{proof}
Let the right side have dimension $r$. The case $r=0$ is immediate.
Use Lemma~\ref{lem:sparse} with columns $J$ and shifts $v_i$. The polynomial
\[
 \Phi(Y)=\det\big(\psi_{j,v_i}(Y)\big)_{1\le i\le r,\,j\in J}
\]
has degree at most $rd\ell\le sd\ell$. At each regular $u$, extracting
one scalar from each column by Lemma~\ref{lem:column} gives
\begin{equation}\label{eq:normalized}
 H(a+u)=\left(\prod_{j\in J}F_j(a+u)\right)\Phi(R_C(u)).
\end{equation}
Every selected column is a nonzero polynomial column since $H\ne0$.
Consequently the product in parentheses is nonzero at every regular $u$.

There is some $u$ with $H(a+u)\Delta_C(u)\ne0$ since both factors are
nonzero polynomials. This gives a regular witness for $\Phi$. The common
center theorem supplies $y\in\smallset{L_2}{n}$ with $z+y$ regular and
$\Phi(R_C(z+y))\ne0$. Equation~\eqref{eq:normalized} at $u=z+y$ brings
back the nonzero minor. In particular the $r$ rows
$f(a+z+y+v_i)$ span the right side of~\eqref{eq:spanning}.

For each row separately, $y+v_i$ is supported on a set $T_i$ of size
strictly less than $L_2+\ell$. If a column annihilates all the grid rows
on the left, its product with $f(a+z+q)$, with $q$ zero off $T_i$, vanishes
on $\Gamma^{T_i}$. Its degree is at most $m$. The grid fact in
Section~\ref{sec:eval} makes it identically zero, so the column annihilates
the $i$th spanning row too. This proves equality by annihilators.
\end{proof}

The intermediate point $z+y$ must be regular. The points in the final grid
of~\eqref{eq:spanning} need no such restriction. For example, $111$ in
Figure~\ref{fig:cube} makes the first determinant zero and detects the
difference.

\Needspace{5\baselineskip}
\section{Finding a base and testing the sum}\label{sec:algorithm}

A good base must work for all nonzero summands, which need not be known
in advance. We first obtain one point for each pencil by the rank
procedure of~\cite[Sections~4--5]{Bounded}. We prove its guarantee here,
then combine these points on a grid of dimension $s$.

\Needspace{5\baselineskip}
\subsection{Starting points from rank increases}\label{sec:start}

For a single pencil $M(x)=A+UX_d(x)V$, let $p$ be the current point,
$P_0=M(p)$, $P_0GP_0=P_0$, and $C=-VGU$.

\Needspace{5\baselineskip}
\begin{lemma}[Rank increase, {\cite[Lemma~2]{Bounded}}]\label{lem:rise}
For $u$ regular for $C$,
\begin{equation}\label{eq:rank}
 \rk M(p+u)>\rk P_0
 \quad\Longleftrightarrow\quad
 (I-P_0G)U R_C(u)V(I-GP_0)\ne0 .
\end{equation}
If a higher rank is attainable, it is attainable at a regular displacement.
\end{lemma}
\begin{proof}
Let $W=R_C(u)V(I-GP_0)$ and $P'=P_0+UW$.
For any column $v$, $w=Wv$ is the unique solution of
\[
 w=X_d(u)V\bigl(v-G(P_0v+Uw)\bigr)
\]
because the coefficient matrix for $w$ is $D_C(u)$. If $M(p+u)v=0$,
the choice $w=X_d(u)Vv$ solves this equation, so $P'v=0$.
Conversely, if $P'v=0$ the equation gives $Wv=X_d(u)Vv$ and $M(p+u)v=0$.
The two kernels agree.

Since $(I-GP_0)GP_0=0$, we have $P'GP_0=P_0$. Thus
$\im P_0\subseteq\im P'$. The map $P_0G$ is a projection onto $\im P_0$,
so strict inclusion is equivalent to $(I-P_0G)P'\ne0$, which gives
\eqref{eq:rank}. For the last claim multiply a nonzero minor of order
$\rk P_0+1$ of $M(p+u)$ by $\Delta_C(u)$. The product is a nonzero
polynomial and takes a nonzero value over $E$.
\end{proof}

Use the data of Theorem~\ref{thm:common} for $(b,h_0)=(d,1)$, with
parameters $L_1,Q_1,B_1$. Assume $|\Gamma|>B_1$.

\algstart{Subroutine $\base(M)$}
\item Set $p=0$. Repeat steps 2 and 3 as a pair $m$ times.
\item In a phase compute $P_0=M(p)$, $k=\rk P_0$, a generalized inverse
$G$ as above, and $C=-VGU$. Compute $z=\ctr(C)$ using the single-pencil data.
\item Scan $y\in\smallset{L_1}{n}$ for $\rk M(p+z+y)>k$.
If successful replace $p$ by $p+z+y$ for the first success.
Otherwise retain $p$. After the last phase return $p$.
\algend

If any rank increase is possible, some entry on the right of~\eqref{eq:rank}
gives a linear objective with a regular witness. The common center theorem
produces a successful trial in the scan. After $m$ phases the rank is
maximal, since either some phase had no improvement or the rank has
increased at least $m$ times. In particular, if $\det M$ is a nonzero
polynomial then $\det M(\base(M))\ne0$.

\Needspace{5\baselineskip}
\subsection{Mixing the starting points}\label{sec:mix}

Choose a single ordered grid of size
\begin{equation}\label{eq:grid}
 g=B_1+B_2+sm+m+1.
\end{equation}
For arbitrary $K$ we take $1,t,\ldots,t^{g-1}$ in $K(t)$. For the
direct rational algorithm we take $0,1,\ldots,g-1$ in $\Q$.
Section~\ref{sec:field} explains how to carry out the computation over the input field.

For $p_j=\base(M_j)$ consider $a(\lambda)=\sum_j\lambda_jp_j$.
For every nonzero $F_j$, the polynomial $F_j(a(\lambda))$ is nonzero
because its value at $\lambda=e_j$ is $F_j(p_j)\ne0$. The product over
just these $j$ is nonzero and has degree at most $sm$, with empty product
one. Since $g>sm$, some $\lambda\in\Gamma^s$ gives a good base.
The unit vectors used in this argument need not lie on the grid.

\algstart{Algorithm $\mainalg$ for~\eqref{eq:input}}
\item Pad the matrices, construct the grid and factor the variable
coefficients. Compute $p_j=\base(M_j)$ for all $j$.
\item Scan $\lambda\in\smallset{s+1}{s}$. For each $\lambda$ set
$a=\sum_j\lambda_jp_j$. Form $C_j=-V_jG_jU_j$ using generalized inverses
of $M_j(a)$ and assemble $C$ as in~\eqref{eq:joint}.
\item For this candidate compute $z=\ctr(C)$ with the joint data.
Scan $q\in\smallset{L_2+\ell}{n}$ and test whether
$\sum_j c_j\det M_j(a+z+q)\ne0$.
\item Return $0$ if any such test succeeded and $1$ otherwise.
\algend

\Needspace{5\baselineskip}
\begin{proposition}\label{prop:correct}
Over $E$ the algorithm returns $1$ exactly when $P=0$. The list of final
evaluation points, with both scans completed, preserves all linear relations
among the $F_j$.
\end{proposition}
\begin{proof}
A formal relation holds on every row tested. Conversely,
$\Gamma^s\subseteq\smallset{s+1}{s}$, so a good candidate is tested.
By Proposition~\ref{prop:span} the rows from this candidate alone span
the full evaluation space. Any column annihilating every tested row
annihilates the coefficient rows as well. Apply this to $(c_j)_j$.
\end{proof}

A trial at a bad base can only report an actual nonzero value of the sum.
There is no step that divides by a possibly zero summand. We take the
empty determinant to be one and the empty sum to be zero. These conventions
also cover $m=0$, $s=0$ and $n=0$. When $d=0$ all admissible pencils are
constant and the response has order zero.

\Needspace{5\baselineskip}
\section{Elementary operations and scalar sizes}\label{sec:cost}

We specify implementations so that the work and the size estimates refer
to the same computation. All scans have a fixed order and may visit every
candidate, keeping the first success. Arrays are accessed one cell at a
time. Loop control, address calculations and writing a new array are
charged. At a scalar arithmetic step we bound both operands and the result.
For consecutive steps the work adds and the largest size is the maximum
over the steps, including unsuccessful trials.

\Needspace{5\baselineskip}
\subsection{Numerical linear algebra}\label{sec:elimination}

Padding a pencil replaces $A_{j0}$ by $A_{j0}\oplus I$ and each $A_{ji}$
for $i>0$ by $A_{ji}\oplus0$. This preserves the determinant and the
coefficient ranks. If active positions are specified by flags, a pair of
flag reads determines whether to copy a cell or to fill it by a zero or
one. Simultaneous permutation of rows and columns proves the same block
identity. The work is $O(s(n+1)(m+1)^2)$.

\heading{Elimination.}
Here is a convenient form of the procedure in~\cite[Section~8]{Bounded}.
For a numerical $p$ by $q$ matrix $M$ start with $G=0$ of size $q$ by $p$
and empty lists of pivot rows $I$ and columns $J$. At each of $q$ passes
form
\[
 R=M-MGM,\qquad D=I_q-GM,\qquad A=I_p-MG .
\]
If $R=0$ keep the state. Otherwise select the first $u=R_{ij}\ne0$,
append $i,j$ to the two lists, and replace
\begin{equation}\label{eq:elim}
 G\ \longleftarrow\ G+D_{:,j}u^{-1}A_{i,:}.
\end{equation}
When a width-$d$ factorization is requested, save $R_{:,j}$ as the next
column and $u^{-1}R_{i,:}$ as the next row of the two factors if a slot
remains. Unused slots stay zero. The lists need only be used in the proof.

Inductively, $G$ is supported on $J\times I$, the rows $I$ of $MG$ are
identity rows, and the columns $J$ of $GM$ are identity columns. Indeed
$R=AM=MD$, so the next pivot uses a new row and a new column. The correction
in~\eqref{eq:elim} is supported on the enlarged rectangle. Multiplying it
on the left by $M$ gives $R_{:,j}u^{-1}A_{i,:}$, adding $A_{i,:}$ in row
$i$ and zero in all old pivot rows. Multiplication on the right gives
$D_{:,j}u^{-1}R_{i,:}$, with the analogous effect on columns. It follows that
\[
 G[J,I]M[I,J]=I_{|J|},\qquad G[J,I]=M[I,J]^{-1}.
\]
At termination $R=0$ since either a pass found no pivot or all columns were
selected. Therefore $M=MGM$ and $|J|=\rk M$, using the inverse minor for
one inequality and the support of $G$ for the other. The increment of
$MGM$ is $R_{:,j}u^{-1}R_{i,:}$, exactly the contribution of the saved
factor pair. If $\rk M\le d$ their product is $M$. Outside the promise we
still save at most $d$ pairs and evaluate the original pencil.

A product of a $p$ by $q$ and a $q$ by $r$ matrix uses $q$ multiplications
and $q$ additions per cell starting at zero, with a constant number of
accesses and index steps per iteration. Each pass uses a constant number
of matrix products, an entry scan and entrywise updates. For dimensions at
most $w$, including any factor width, the work of a call is $O((w+1)^4)$.

\heading{Numerical determinants.}
First test rank, returning zero if the order-$m$ matrix is singular.
For a nonsingular current matrix $M$ whose first $k-1$ rows are identity
rows, choose $i\ge k$ with $(M^{-1})_{ki}\ne0$ by a scan. Such an $i$
exists from $(M^{-1}M)_{kk}=1$, since $M_{ik}=0$ for $i<k$.
Replace row $i$ by $e_k^{\mathsf T}$, then interchange rows $i,k$.
Expanding $e_k^{\mathsf T}$ in the old rows shows that the determinant
multiplier is $(M^{-1})_{ki}$ with a minus sign if $i\ne k$. The first
$k$ rows are now fixed, and the matrix remains invertible. After $m$
rounds we have the identity, so return the reciprocal of the running product
of the signed multipliers. Recomputing the inverse each round costs a total
of $O((m+1)^5)$ operations. This implementation keeps matrix entries among
the original entries and $0,1$.

\Needspace{5\baselineskip}
\subsection{Counting the searches}\label{sec:counts}

Write $w=1+m+n$ and hide constants depending on the two fixed test families,
$s$ and $d$. To scan $\smallset{k}{a}$, use words of length $k-1$ over
one idle command and the $ag$ commands that assign a grid element to a
coordinate. Apply them starting from zero. Every required vector occurs
and repeated assignments cause no problem. For $k\ge1$ this visits
\[
                 D(k,a)=(1+ag)^{k-1}
\]
words. Even writing a fresh array on each assignment costs $O(k(a+1))$
per word. This enumeration counts duplicates. In the score, in contrast,
enumerate the $n^{k_p}$ index tuples for each test $p$ and retain just the
strictly increasing ones. The arities, comparison lengths, expression trees
and integer constants of the tests are fixed. Thus each score costs
$O(Q+1)$ once its array is known, including the tests of the empty tuple.
Constants are built by additions and negation in the field.

All response matrices have order $O(w)$. Computing a score at a proposed
point from $C$ costs $O(w^4+Q+1)$ including the singularity test, elimination
and matrix multiplication. The work for one center of type $i=1,2$ is
therefore bounded up to a fixed factor by
\[
 Z_i=(Q_i+1)D(L_i,n)(w^4+Q_i+1).
\]
Pencil evaluation takes $O((n+1)(m+1)^2)$ operations. Factoring all coefficients,
assembling the direct sum by indexed copies, mixing the points or evaluating
a weighted sum of determinants each fits in $O(w^5)$ for fixed $s,d$.
Including the scans at the end of the rank phases, a bound for the working
field computation is
\begin{equation}\label{eq:time}
 O_{s,d}\!\left(
  (g+1)^2+(m+1)(w^5+Z_1)
  +D(s+1,s)\bigl(Z_2+D(L_2+\ell,n)w^5\bigr)
 \right).
\end{equation}
Here $D(L_1,n)w^4\le Z_1$ and the factor $(g+1)^2$ allows even rebuilding
each grid element separately. Equations~\eqref{eq:bounds} and~\eqref{eq:grid}
make~\eqref{eq:time} polynomial in $w$ because both search depths and all
arities are fixed. Trial vectors are built by coordinate writes. The
implementation never encodes a vector in one integer.

\Needspace{5\baselineskip}
\subsection{Bounding the height throughout the computation}\label{sec:height}

Use the working field $E=\Q$ with grid $0,1,\ldots,g-1$ for rational input.
For arbitrary $K$ take $E=K(t)$ with grid $1,t,\ldots,t^{g-1}$.
These powers are distinct in every characteristic. Extending the field
preserves the ranks of constant matrices by minors and the zero status
of a formal polynomial by injectivity on coefficients. For instance
$x^2-x$ vanishes at every point of $\mathbb F_2$ but survives at $t$.
It is the difference of the determinants of $\diag(x,x)$ and $(x)$.

Take $R=\Z$ or $K[t]$ respectively. A scalar has height at most $U$ if
it has a representation $a/b$ in $\operatorname{Frac}(R)$ with $b\ne0$,
where both absolute values are at most $2^U$ or both degrees are at most
$U$, respectively. Include zero at height zero. Let $\hts$ be the smallest
such nonnegative integer. A reduced pair attains it, since cancellation
cannot increase either size. Direct fraction arithmetic gives
\[
 \hts(xy)\le\hts(x)+\hts(y),\qquad
 \hts(x\pm y)\le\hts(x)+\hts(y)+1 .
\]
Negation and inversion of a nonzero scalar preserve height. A dot product of
length $q$ with operand heights bounded by $U,V$ has every partial sum of
height at most $q(U+V+1)$.

For an order-$k$ matrix $M$ of height at most $U$ entrywise, multiply
by the product of all $k^2$ denominators. The resulting entries have
size at most $(1+k^2)U$ in the respective logarithmic or degree measure.
The determinant expansion uses $k!$ products of $k$ entries and
$k!\le2^{k^2}$. Restoring the denominator and applying the same estimate
to cofactors gives
\begin{equation}\label{eq:height}
 \hts(\det M)\le(k+1)^3(U+1),\qquad
 \hts((M^{-1})_{ij})\le 2(k+1)^3(U+1)
\end{equation}
when the inverse is defined. The expansion is only a size estimate.

A polynomial number of arithmetic operations alone would allow repeated
squaring. To see why heights stay polynomial here, we examine every quantity
that persists between iterations.
\begin{enumerate}[label=\textup{(\roman*)}]
\item During elimination every $G$ is an inverse of a minor of the
\emph{original} matrix, padded by zeros. Thus~\eqref{eq:height} bounds all
its entries independently of the pass number. Every temporary value in
\eqref{eq:elim} or in the saved factors comes from a fixed number of products,
sums and scalar quotients with these data. The dot product bound applies
also to all partial sums. During a determinant computation the matrices
use only original entries and $0,1$. The height of the running product is
at most $m$ times the bound for one inverse entry.
\item Grid elements have height at most $g$. In a center computation the
only changing point is $z$, a sum of at most $Q_i$ grid displacements.
Including trials, its coordinates have height at most
$U_i=(Q_i+1)(g+1)$. Every probe recomputes $D_C(z+y)$ and its inverse
from the same $C$. Part (i) and the fixed test expressions then give
polynomial heights in $w,g$ and the height of $C$.
\item Each rank phase adds at most $U_1+g+2$ to a point's coordinate
height. All starting points therefore have coordinate height at most
$m(U_1+g+2)$. The mixing sum has $s$ products with grid scalars.
The joint search adds at most $U_2+g+2$ to the resulting height.
All pencil evaluations use the original coefficients at points covered
by these bounds. Each array $-V_jG_jU_j$ is built afresh from these
evaluations and the original factors. No inverse from one phase is used
as the matrix input to the next.
\end{enumerate}
Consequently, for a polynomial $J_{s,d}$, every scalar in this computation
has height at most $J_{s,d}(w+H_0)$, where $H_0$ bounds input heights.
All estimates apply to the full scans, without using the rank promise.

\Needspace{5\baselineskip}
\subsection{Returning to the input field}\label{sec:field}

For $K(t)$, $H_0=0$. Set $J\ge g$ to a polynomial majorant for the
height bound. Store reduced numerator and denominator arrays of length
$J+1$ over $K$. Cross-products and sums use degree capacity $2J$.
Reduce by the polynomial gcd before returning to capacity $J$. A zero test
scans the numerator. An inverse exchanges the two arrays after the zero
test. This realizes all operations by arithmetic and zero tests in $K$.

For clarity, in degree capacity $D$ even a triple loop over output
positions and pairs of input positions gives convolution in $O((D+1)^3)$
elementary operations. A scan finds the leading nonzero coefficient or certifies zero.
Long division needs at most $D+1$ leading-term cancellations. Each uses at
most one such product and an array subtraction. The Euclidean algorithm
uses at most $D+2$ divisions by strict degree decrease after the first step.
Thus $O((J+1)^5)$ operations per simulated field step suffice, including
reduction, exact divisions and array copies. Initializing constant arrays
and the grid of powers costs polynomial work as well.

For $\Q$, take $H_0=H$. A field operation costs one unit. We separately
bound the bit lengths needed to perform it with reduced fractions.
If both operands have height at most $U$, the
absolute values of unreduced numerators and denominators are bounded by
$2^{2U+1}$. Remainders used for a gcd never exceed the maximum initial
absolute value. Thus $2U+3$ bits suffice including a sign. This bound
applies with $U=J_{s,d}(w+H)$ to the same direct execution, independently
of any supplied height estimate.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:main}]
The two fixed families are furnished by Theorem~\ref{thm:common}, proved in
Appendix~\ref{app:center}. Proposition~\ref{prop:correct} and injectivity of
the field extension give the decision. Combine~\eqref{eq:time} with the
simulation and height bounds. The loop counts, grid length and a polynomial
capacity over $K(t)$ can be computed from the dimensions by additions and
fixed powers, using repeated addition even for multiplication. All intermediate
counts are polynomially bounded, so this initialization also takes polynomial
time. Taking common polynomial majorants gives $T_{s,d}$ and $B_{s,d}$.
\end{proof}

\Needspace{12\baselineskip}
\begin{corollary}\label{cor:relations}
For each fixed $s,d$, one can compute a basis over $K$ of all linear
relations among the $F_j$ in deterministic polynomial time.
\end{corollary}
\begin{proof}
Retain the rows of Proposition~\ref{prop:correct} computed over $K(t)$.
There are polynomially many. Multiply each by the product of its $s$
denominators. The resulting polynomial row has polynomial degree by
Section~\ref{sec:height}. Expand it into coefficient rows over $K$.
A column over $K$ annihilates this matrix exactly when it annihilates all
the original evaluation rows. For this coefficient matrix $M$ use
Section~\ref{sec:elimination} to compute $G$ and the pivot columns $J$.
Then $I-GM$ maps onto $\ker M$, since $MGM=M$ and $I-GM$ fixes
$\ker M$. Its columns in $J$ are zero. Its remaining columns are independent
because their restriction to the rows outside $J$ is the identity. These
columns give the desired basis.
\end{proof}

\heading{Application to principal minors.}
Given $s$ matrices $A_j$ of order $n$, consider the vectors
$\pi(A_j)=(\det A_j[I,I])_{I\subseteq[n]}$. Their relation space is exactly
that of the polynomials $\det(I_n+\diag(x)A_j)$, by the coefficient
identity in Section~\ref{sec:related}. The $i$th variable affects only row $i$.
Thus the corollary applies with $d=1$, even though each vector has $2^n$ entries.

\appendix
\Needspace{5\baselineskip}
\section{Proof of the common center theorem}\label{app:center}

We give a self-contained proof of Theorem~\ref{thm:common}, following the
finite observation argument of Matoya~\cite[Sections~6--7]{Bounded}.
Only this appendix constructs the tests. Its two tasks are to reduce the
number of coordinates needed by a witness and to show that a finite list
of tests suffices for this reduction. All arrays have block size $b$ and
all fields in the proof are infinite.

\Needspace{5\baselineskip}
\subsection{A local condition and the reduction of support}\label{app:descent}

For an array $A$ on $k$ labels, a \emph{witness} for $\phi$ is a regular
$x\in E^k$ with $\phi(R_A(x))\ne0$. Say that $A$ permits omission at
degree $h$ if each objective of degree at most $h$ having a witness has
one with a zero coordinate. The omitted coordinate can depend on the
objective.

Fix a test family $\B$. A change $A\to A'$ between arrays of the same
size over the same field is \emph{stable at degree $h$} if, for every
$p\in\B$ and every increasing tuple $I$ of its arity,
\begin{align*}
 p(A[I])\ne0&\ \Longrightarrow\ p(A'[I])\ne0,\\
 p(A[I])=0\ \text{ and }\ \deg p\le h&\ \Longrightarrow\ p(A'[I])=0 .
\end{align*}
We measure test degrees over $\Z$ before specialization. Call $A$
\emph{adequate at degree $h$} if every such $A'$ permits omission at
degree $h$. The unchanged array is included.

\Needspace{5\baselineskip}
\begin{lemma}[Finite observations]\label{lem:finite}
Given $b,h_0$, one can fix $\B$ and $L\ge1$ so that in every array $C$
and every set of at least $L$ labels there is a nonempty tuple $I$ for
which $C[I]$ is adequate at some $h\ge h_0$.
\end{lemma}

We first deduce the common center theorem, postponing the proof of
Lemma~\ref{lem:finite} to Sections~\ref{app:pivots}--\ref{app:tree}.

\begin{proof}[Proof of Theorem~\ref{thm:common} from Lemma~\ref{lem:finite}]
First take $z=0$. Suppose an objective $\phi_0$ of degree at most $h_0$
has a witness.
In addition to $\phi_0$ with assigned bound $h_0$, allow the objectives
\begin{equation}\label{eq:aux}
 \phi_{p,I}(Y)=p\big((C+CYC)[I]\big)
 \quad\text{for }p(C[I])=0,\qquad\text{with assigned bound }\deg p.
\end{equation}
A witness for one of these makes a previously zero observation nonzero.
This enlarges the set of objectives during the proof. A smaller witness
for any one of them will suffice, since an improvement in the score is
ruled out at the center.

For a label set $S$, let $\beta(S)$ be the least $h\ge h_0$ at which
some nonempty tuple in $S$ is adequate in the original array $C$.
Use $+\infty$ if there is no such tuple. Then
\[
 T\subseteq S\quad\Longrightarrow\quad \beta(T)\ge\beta(S).
\]
Choose a smallest $S$ supporting a witness $x$ for any allowed objective
$\phi$ of assigned bound at most $\beta(S)$. Such a set exists since the
full set works for $\phi_0$.

Suppose $|S|\ge L$. Choose a tuple $I$ attaining $h=\beta(S)$ and write
$x=w+y$ with $w$ supported on $S\setminus I$ and $y$ on $I$.
Choose $v=\lambda w$ regular so that all observations initially nonzero
remain nonzero at $C^v$ and $v+y$ witnesses $\phi$. Indeed, regularity
and the old nonzero conditions hold at $\lambda=0$, and the witness
condition holds at $\lambda=1$. Each condition excludes finitely many
parameters after clearing denominators.

If a zero test of degree at most $h$ on a subtuple of $I$ becomes
nonzero at $C^v$, then $v$ witnesses its objective~\eqref{eq:aux} on
$S\setminus I$. Otherwise $C[I]\to C^v[I]$ is stable at degree $h$.
By Lemma~\ref{lem:translation}, translating by $v$ and restricting to $I$
turns $\phi$ into a polynomial of degree at most $h$ in the new response
entries, with witness $y|_I$. Adequacy permits omission of a coordinate
in $I$. Pad by zeros and add $v$ to get a witness for $\phi$ on a proper
subset of $S$. In either case the assigned bound is at most $h$ and
minimality is contradicted. Hence $|S|<L$. Computing every $\beta$ on
the original array is essential to the monotonicity used here.

It remains to put the witness on the grid while preserving all old nonzero
observations. Write $J_A(x)=\adj(D_A(x))X_b(x)$, so $R_A=J_A/\Delta_A$
at regular points. For any objective of degree at most $h_*$ the expression
\begin{equation}\label{eq:clear}
 \Delta_C(x)^{h_*+1}\phi\big(J_C(x)/\Delta_C(x)\big)
\end{equation}
is a polynomial divisible by $\Delta_C$. Its degree is at most
$N+h_*(N+1)$ by the determinant and cofactor expansions. Its nonzero
values are exactly the witnesses. Form the product of~\eqref{eq:clear}
for the chosen objective and for each initially nonzero observation,
using the formula in~\eqref{eq:aux} also for these observations. On the
coordinate subspace $S$, each factor is nonzero as a polynomial, the first
by the witness and the others at zero. The product has degree at most $B$
in~\eqref{eq:bounds}. The grid fact now gives one point supported on $S$
where they all survive. If the chosen objective were auxiliary, the score
would increase, contrary to the assumption. This gives a grid witness
for $\phi_0$.

Finally at a regular center $z$ start with $C^z$ and compose the original
objective with the affine map in~\eqref{eq:trans}. A witness $u$ becomes
$u-z$. Equations~\eqref{eq:prod} and~\eqref{eq:assoc} transport regularity
and scores. The result at zero gives the required $z+y$, and the converse
is immediate.
\end{proof}

\Needspace{5\baselineskip}
\subsection{Detecting omission by minors}\label{app:pivots}

For a fixed degree $h$ and an array $A$ on $k$ labels, form the vector polynomial
\begin{equation}\label{eq:tensor}
 V_{h,A}(x)=\Delta_A(x)\big(\Delta_A(x),\vecop J_A(x)\big)^{\otimes h}.
\end{equation}
Each vector coordinate is indexed by a list of $h$ slots. A slot is either a star, for $\Delta_A$,
or a matrix position $(i,u,j,v)$, with labels $i,j\in[k]$ and internal
indices $u,v\in[b]$. Take the product of the chosen entries and multiply
by the extra determinant. An empty tensor product is one. Every objective
of degree at most $h$ becomes a linear functional of this vector after
multiplication by $\Delta_A^{h+1}$, using stars to fill unused slots.
The vector is zero at singular points.

Let $U_h(A)$ be the span of the coefficient columns of~\eqref{eq:tensor}.
Let $P_h(A)$ be the span of the corresponding columns of every proper
principal block restriction, including the empty one, padded back into
the ambient positions. For an increasing injection $\iota$ of labels,
padding sends a position to the position with its labels renamed and puts
zeros in all other positions. By Lemma~\ref{lem:translation},
\[
 V_{h,A}(\iota_*x)=\iota_* V_{h,A[\iota]}(x)
\]
at regular and singular points alike, where $\iota_*$ also denotes padding
of points. Since the field is infinite, this is a polynomial identity.
Consequently $P_h(A)\subseteq U_h(A)$. Equality implies omission at degree
$h$. Indeed a witnessing functional detects a coefficient column of $U_h$,
hence a padded column from some proper restriction. Its polynomial on that
restriction takes a nonzero value, providing the desired witness.

For fixed $b,h,k$ both spaces are column spans of finite matrices of
integer polynomials in the blocks of $A$. To construct these matrices
use formal entries over $\Z$ and all monomials in $x$ up to the degree
bound from~\eqref{eq:clear} with $N=kb$ and $h_*=h$.
Order positions lexicographically, placing the star first in each slot.
Call a position a pivot of a space if it is the first nonzero position
of some vector of the space. For a column span, this occurs precisely when
including that row increases the rank of the row prefix. Indeed, then and
only then does some combination vanish on the preceding rows and survive
on the new one. The number of pivots is the dimension. All pivot sets
are therefore determined by the zero statuses of the minors of the two
coefficient matrices. Call these minors the \emph{minor tests} for $h,k$.

\Needspace{5\baselineskip}
\subsection{Two finiteness arguments}\label{app:orders}

We use the following elementary forms of Dickson's and Higman's
lemmas~\cite{Dickson,Higman}. For a fixed $a$, every infinite sequence
in $\N^a$ has an infinite coordinatewise nondecreasing subsequence.
Extract successively in each coordinate, using that a sequence of natural
numbers either repeats a value infinitely often or has a strictly increasing
subsequence. The same conclusion holds for a finite alphabet with equality.

For either such alphabet, compare finite words by matching the letters of
the first to greater or equal letters of the second in increasing positions.
Every infinite sequence of words contains an earlier word that embeds in
a later one. To prove this, suppose a sequence without such a pair exists.
At each position choose a shortest word allowing the prefix to extend to
an infinite sequence without a pair. The resulting sequence itself has
no pair. Each word is nonempty, say $w_i=u_i a_i$ with last letter $a_i$.
Take indices $i_1<i_2<\cdots$ with nondecreasing last letters. The sequence
\[
 w_1,\ldots,w_{i_1-1},u_{i_1},u_{i_2},\ldots
\]
still has no pair. An embedding from the prefix would work in the old
sequence, and an embedding between shortened words extends by matching
the last letters. This contradicts shortest choice at $i_1$.

\heading{First application, fixed degree.}
A position on $i$ labels embeds in one on $j$ labels if an increasing
injection $[i]\to[j]$ sends it to the latter. To encode a position, record
which slots are stars and the internal indices of all other slots. For
fixed $b,h$ these data have finitely many possibilities. Then write one
letter per label, consisting of $2h$ bits indicating its row and column
occurrences in the slots. Retain unused labels as zero letters.
For equal fixed data, a word embedding by equality is exactly a position
embedding. Thus every infinite sequence has a comparable pair, by first
choosing a subsequence with fixed data.

It follows that some $a(b,h)$ suffices for a comparable pair whenever we
choose one position at each size $1,\ldots,a(b,h)$. Otherwise the tree
of finite choices avoiding a pair has arbitrarily long paths and finitely
many children per node. Choosing at each step a child with arbitrarily long
continuations gives an impossible infinite path.

An array is \emph{homogeneous} for a test list if each test has constant
zero status on all increasing tuples of its arity. Values themselves may vary.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:pivot}
If an array has at least $a(b,h)$ labels and is homogeneous for all minor
tests at degree $h$ and sizes up to $a(b,h)$, some nonempty initial segment
$A$ of at most that size satisfies $P_h(A)=U_h(A)$.
\end{lemma}
\begin{proof}
If all these equalities fail, choose on each initial segment a pivot of
$U_h$ missing from $P_h$. Some earlier pivot embeds in a later one.
Homogeneity of the minor tests at the earlier size makes the earlier
pivot available on the restriction to the image of that embedding.
Pad a vector witnessing it into the later segment. Its first nonzero
position is the later pivot since increasing relabeling preserves order.
It belongs to $P_h$ there by proper restriction, a contradiction.
\end{proof}

\heading{Second application, varying degrees.}
Equality of the spaces may be lost under a stable change because the
minor tests may have degree greater than $h$. Raising $h$ changes the
minor tests. To control this process we retain polynomial equations that
explain such failures.

For a test $p$ on $k\ge1$ labels, write $p\in\Z[Z][Y]$. The variables
$Y$ are the entries of blocks meeting label one. The others, $Z$, are
exactly the array on the trailing $k-1$ labels. Order $Y$ by taking
the diagonal block first, then the pairs of blocks $(1,j),(j,1)$ for
$j=2,\ldots,k$, using a fixed order inside each block. Use lexicographic
order on exponents, first variable most significant. This is a well-order
at fixed $k$, compatible with multiplication. For $p\ne0$ the leading
coefficient $\lc(p)$ is a polynomial on the trailing labels.

A rule for a nonzero $p$ requires $p=0$ and $\lc(p)\ne0$ on every
increasing $k$-tuple, evaluating the second test on its trailing labels.
A history is a finite list of rules. Satisfaction passes to restrictions.
Encode the leading $Y$ monomial by its diagonal exponent vector in
$\N^{b^2}$ and the word of $k-1$ vectors in $\N^{2b^2}$ for the pairs of
blocks. Keep zero letters. Compare diagonal vectors coordinatewise and
words by embedding. By the two subsequence arguments above, every infinite
sequence of these records contains a comparable pair, even across degrees.
A comparison means divisibility of leading monomials after an increasing
relabeling fixing label one. Indeed relabeling only inserts zero exponents,
so it preserves the monomial order, and its substitution on $Z$ is injective.

\Needspace{5\baselineskip}
\subsection{Extracting a new equation}\label{app:equation}

Call a rule \emph{new} for a history if no record in the history embeds
in its record under the preceding comparison.

\Needspace{5\baselineskip}
\begin{lemma}\label{lem:extract}
Given a history and a test $p$ on $k$ labels one can form a finite list
of new rules such that whenever $A,A'$ satisfy the history over the same
field and $p(A)=0$, $p(A')\ne0$, one listed rule holds on a tuple of $A$.
\end{lemma}
\begin{proof}
Induct first on $k$ and then on the leading $Y$ monomial. For $k=0$
the two values of the integer constant coincide. The zero polynomial
also admits no such pair of arrays. Otherwise write the leading term
as $uY^\beta$.

If an old record embeds, choose an embedding and denote its renamed
equation by $q$, with leading term $vY^\gamma$. Here $\gamma\le\beta$
coordinatewise. Form
\[
                        p'=v p-uY^{\beta-\gamma}q .
\]
The leading terms cancel. The old equation vanishes on both arrays
and $v$ is nonzero on both. Hence $p'(A)=0$ and
$p'(A')=v(A')p(A')\ne0$, with $v$ evaluated on trailing labels.
Use the list for $p'$. This calculation needs no division and works
in all characteristics.

Otherwise the rule for $p$ is new. Include it and both recursive lists
described next. If $u(A)\ne0$ the rule itself works. If $u(A)=0$ and
$u(A')\ne0$, use the list for $u$ on the trailing $k-1$ labels.
If both vanish, use the list for $p-uY^\beta$, whose two values are
unchanged. Each recursive call decreases the arity or, at the same arity,
the leading monomial. This constructs a finite list before the field
and the arrays are specified.
\end{proof}

\Needspace{5\baselineskip}
\subsection{A finite list valid for every field}\label{app:tree}

\begin{proof}[Proof of Lemma~\ref{lem:finite}]
Build a tree rooted at the empty history. At a node with history $\mathcal H$
put
\[
 h=\max\bigl(\{h_0\}\cup\{\deg p:p\text{ is an equation of }\mathcal H\}\bigr).
\]
Record the minor tests for this degree at all sizes from $1$ through
$a(b,h)$. For each such test form the list of Lemma~\ref{lem:extract}.
For every rule on these lists record its polynomial and its leading
coefficient and create a child by appending the rule to the history.

Each node has finite branching. An infinite branch would have no comparable
pair of leading records, contrary to the second application in
Section~\ref{app:orders}. The same tree argument used there implies that
the tree is finite. Take $\B$ to be the union of all recorded tests and
choose $k_0\ge1$ at least as large as every recorded arity and every
$a(b,h)$ in the tree.

First consider an array $A_0$ of $k_0$ labels homogeneous for $\B$.
Follow a branch maintaining the assertion that $A_0$ satisfies the current
history. At the current degree, Lemma~\ref{lem:pivot} gives an initial
segment $A$ on which the two spaces agree. If equality persists under
all stable changes at degree $h$, this segment is adequate by
Section~\ref{app:pivots}. Otherwise let $A'$ be a stable change destroying
equality. It satisfies the history, since all old equations have degree
at most $h$ and all old leading coefficients stay nonzero. Some minor test
must have changed from zero to nonzero, because unchanged statuses would
preserve both pivot sets and stability preserves nonzeros. By
Lemma~\ref{lem:extract} some child rule holds on a tuple of $A$.
Homogeneity of $A_0$ for its equation and its leading coefficient,
applied separately, gives this rule on every tuple of $A_0$. Move to
that child, always using the original $A_0$. Finiteness forces an adequate
segment.

Finally, we justify the homogeneous restriction used here. For each
positive arity $k$ color the $k$-subsets by the vector of zero statuses
of the tests of that arity. There are at most $2^{|\B|}$ colors.
The requisite finite Ramsey bound~\cite{Ramsey} follows by induction on $k$.
For $q$ colors and target size $t\ge k$, $q(t-1)+1$ points suffice for
$k=1$. For $k>1$ select $q(t-1)+1$ points successively. After selecting
a point, restrict the remaining set so that every $(k-1)$-subset of it
has the same color upon adjoining that point. This is possible by induction
if we choose the initial size backwards, starting with $k-1$ points left
at the end and replacing each required size $u$ by one plus the
$(k-1)$-subset bound for $u$. Some $t$ selected points have the same
recorded color. Every $k$-subset of them has that color, by its earliest
chosen point.

Apply this bound successively for all positive arities in $\B$, choosing
the required sizes backwards from $k_0$. Earlier homogeneities survive
further restriction. Tests of arity zero have just one tuple. The resulting
initial size $L$ works on any set of at least $L$ labels, proving the lemma.
\end{proof}

All choices in this preparation can be made by finite searches. Enumerate
the finite trees of positions avoiding comparable pairs to find $a(b,h)$,
use integer polynomial arithmetic for the equations and enumerate the
history tree. This proves termination for fixed parameters. It gives no
small bound on the constants as functions of $b,h_0$. These data are fixed
before the input dimensions and field are given.

\Needspace{24\baselineskip}
\Needspace{5\baselineskip}
\section*{Formal verification and scope}
\phantomsection\label{sec:verification}\addcontentsline{toc}{section}{Formal verification and scope}

The proof above is independent of proof software. The companion Lean~4.28.0
development proves Theorem~\ref{thm:main} as
\texttt{BoundedRank.fixed\_sum\_pit}. The following declarations locate the
main steps of the proof.

\begin{center}\small
\renewcommand{\arraystretch}{1.10}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
\textbf{Argument} & \textbf{File} & \textbf{Declaration} \\
\midrule
Sparse shifts (Lemma~\ref{lem:sparse}) & \texttt{PITShift.lean} & \texttt{sparse\_minor}\\
Column factors (Lemma~\ref{lem:column}) & \texttt{PITResponse.lean} & \texttt{ratio\_formula}\\
Preserving the minor (Section~\ref{sec:transfer}) & \texttt{PITResponse.lean} & \texttt{hit\_minor}\\
Decision (Proposition~\ref{prop:correct}) & \texttt{PITSearch.lean} & \texttt{answer\_correct}\\
Full bounds (Theorem~\ref{thm:main}) & \texttt{DetSumPIT.lean} & \texttt{fixed\_sum\_pit}\\
\bottomrule
\end{tabular*}
\end{center}

The interpreter records the decision, elementary work and peak scalar
height in one execution. The theorem includes initialization, the simulation
over the input field and the direct rational bit-length bound. It fixes finite
test data before receiving the dimensions. The explicit preparation procedure
in Appendix~\ref{app:center}, the sharpness example and the algorithm returning
a relation basis in Corollary~\ref{cor:relations} are separate arguments in this paper.

To check the proof, open \texttt{determinant-sum-pit} in a checkout of
\href{https://github.com/tomabou/math/tree/03a08dc173b9beb14ae26e0dd7b71c84de6d29e5}{\texttt{tomabou/math}}.
The proof imports the sibling \texttt{edmonds-coefficient-rank}.
Run \mbox{\texttt{bash scripts/verify.sh -{}-cache}} from the first directory.
For the exact sources of both projects see \texttt{docs/lean-sources.sha256}.
The SHA-256 of that list begins with \texttt{1be94351207a1d6a}.

\Needspace{5\baselineskip}
\section*{Preparation}
\phantomsection\addcontentsline{toc}{section}{Preparation}
OpenAI Codex (GPT-6) assisted with the proof development, the Lean formalization,
the literature search, drafting and revising the manuscript, the Japanese
translation and typesetting. The common center argument and the single-pencil
subroutine are adapted from Kazuki Matoya~\cite{Bounded}, distributed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
We have reorganized the proof and included it here to specify the finite
tests and bounds used in the sum problem.

\Needspace{10\baselineskip}
\begingroup
\small
\phantomsection
\endgroup
\end{document}